\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[a4paper,margin=31mm,headheight=14pt]{geometry}
\usepackage{amssymb}
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\usepackage[hidelinks,pdfauthor={Ivan Reznikov},
  pdftitle={Linear independence of values and derivatives of digit power series}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\push}{_{\!*}}
\DeclareMathOperator{\sys}{sys}
\DeclareMathOperator{\dist}{dist}
\title[Linear independence for digit power series]
{Linear independence of values\\ and derivatives of digit power series}
\author{Ivan Reznikov}
\address{ITMO University, Saint Petersburg, Russia}
\email{ir6.edu@gmail.com}
\date{}

\begin{document}
\begin{abstract}
Let $f(z)=\sum_{n\ge1}a_nz^n$, where $(a_n)$ is a sequence of zeros
and ones that is not eventually periodic. We prove that $1$, $f(1/b)$
and $f'(1/b)$ are linearly independent over $\mathbb{Q}$ for every
integer $b\ge4$. In base four, an entropy bound alone leaves open
the case in which every finite binary word occurs. We settle this case
by recurrence on the space of translates of planar lattices.

Now fix an integer $b\ge2$ and let $(a_n)$ be a sequence of base-$b$
digits that is not eventually periodic. Let $p(\ell)$ count its
distinct blocks of length $\ell$ and put
$h=\lim_{\ell\to\infty}\ell^{-1}\log p(\ell)$. For $P\in\mathbb{Q}[x]$
of degree $d\ge1$, we show that rationality of
$\sum_{n\ge1}P(n)a_n b^{-n}$ forces $h\ge 2\log b/(d(d+3))$.
For $d=1$ we prove the strict bound $p(\ell)>b^{\ell/2}$ at every
positive length. If $h=0$, then $1$ and all the values
$f^{(j)}(1/b)$, $j\ge0$, are linearly independent over $\mathbb{Q}$.
\end{abstract}
\maketitle

\section{A digit series and its derivative}\label{sec:intro}

Let $f(z)=\sum_{n\ge1}a_nz^n$ with $a_n\in\{0,1\}$. For any integer
$b\ge2$, the base-$b$ expansion shows that $f(1/b)$ is rational
if and only if $(a_n)$ is eventually periodic.
Does irrationality persist after differentiation? The coefficients
$na_n$ of $zf'(z)$ can be arbitrarily large, so the digit criterion
no longer applies directly. For $b\ge4$ we prove a stronger conclusion.

\begin{theorem}[Binary digits]\label{th:binary}
If $a_n\in\{0,1\}$ for all $n\ge1$ and the sequence is not eventually
periodic, then for every integer $b\ge4$ the three numbers
\[
                     1,\qquad f(1/b),\qquad f'(1/b)
\]
are linearly independent over $\Q$.
\end{theorem}

Throughout, $b\ge2$ is an integer and $a_n\in\{0,\ldots,b-1\}$.
Eventual periodicity means that $a_{n+r}=a_n$ for some fixed $r\ge1$
and all sufficiently large $n$. For $0\ne P\in\Q[x]$ write
\[
                 S_P=\sum_{n\ge1} P(n)a_n b^{-n}.
\]
A digit graph is a finite directed graph with edges labelled by digits.
We require distinct labels on edges leaving the same vertex. The
adjacency matrix counts edges, including parallel edges. A tail follows
the graph if the labels of some infinite path spell that tail.

\begin{theorem}[Affine weights]\label{th:graph}
Suppose a tail follows a digit graph of spectral radius at most $\sqrt b$.
For every nonzero $P\in\Q[x]$ of degree at most one,
\[
                 S_P\in\Q \quad\Longleftrightarrow\quad
                 (a_n)_{n\ge1}\ \text{is eventually periodic}.
\]
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{th:binary}]
Two loops labelled $0$ and $1$ at one vertex give spectral radius
$2\le\sqrt b$. For $P(x)=Ax+C$,
\begin{equation}\label{eq:affine}
                    S_P=Cf(1/b)+(A/b)f'(1/b).
\end{equation}
Thus any nontrivial rational relation gives $S_P\in\Q$ for some $P\ne0$.
\end{proof}

Let $p(\ell)$ count the distinct contiguous words of length $\ell$
anywhere in $(a_n)$, including the initial word. Put
\[
          h=\lim_{\ell\to\infty}\frac{\log p(\ell)}{\ell}
           =\inf_{\ell\ge1}\frac{\log p(\ell)}{\ell}.
\]
Here and below $\log$ is natural. The equality follows from
$p(j+k)\le p(j)p(k)$ and subadditivity.

\begin{corollary}[Strict bound at each length]\label{cor:strict}
If $(a_n)$ is not eventually periodic and $S_P\in\Q$ for a polynomial
of degree one, then $p(\ell)^2>b^\ell$ for every $\ell\ge1$.
In fact no tail can be split into successive words from a fixed set
of $m$ words of length $\ell$ with $m^2\le b^\ell$.
\end{corollary}

\begin{proof}
Make a vertex for each proper prefix of the $m\ge1$ words, including
the empty prefix. An edge appends one digit, returning to the empty
prefix upon completion of a word. The graph is strongly connected.
For $\lambda=m^{1/\ell}$, give a prefix $u$ the weight
$\lambda^{|u|-\ell}$ times the number of words extending $u$.
The empty prefix has weight one. The weights on successors, counted
with multiplicity, sum to $\lambda$ times the weight at $u$.
Thus the spectral radius is $\lambda$, and Theorem~\ref{th:graph}
applies if $m^2\le b^\ell$. Taking all length-$\ell$ factors gives
the first assertion.
\end{proof}

For an alphabet of size $m$, the elementary bound $p(\ell)\le m^\ell$
contradicts \eqref{eq:global} below when $d=1$ and $m^2<b$. For two
digits in base four, equality can persist at every length.

\begin{example}\label{ex:all}
Concatenate the binary words of each length in lexicographic order,
increasing the length from one onwards. The sequence starts with
$0\,1\,00\,01\,10\,11\,000\,001\cdots$. It has $p(\ell)=2^\ell$
for every $\ell$ and cannot be eventually periodic, since a preperiod
of length $t$ and a period $r$ would give $p(\ell)\le t+r$.
In base four, $p(\ell)^2=4^\ell$ identically. Nevertheless
Theorem~\ref{th:binary} gives, for example,
$\sum_{n\ge1}(2n-1)a_n4^{-n}=\tfrac12 f'(1/4)-f(1/4)\notin\Q$.
\end{example}

\subsection{Polynomial weights}
For a probability vector $\mu$ put $H(\mu)=-\sum_u\mu(u)\log\mu(u)$
with $0\log0=0$. Fix $\ell\ge1$ and an interval $(I,I+W]$ of integers.
Read consecutive disjoint $\ell$-blocks from $I+1$, ignoring the final
$W\bmod\ell$ digits. Write $\mu$ for their empirical distribution.
It records frequencies on this particular grid. Its support contains
at most $p(\ell)$ words, so $H(\mu)\le\log p(\ell)$.

\begin{theorem}[Block entropy]\label{th:poly}
Suppose $P\in\Q[x]$ has degree $d\ge1$, $S_P\in\Q$, and the digits
are not eventually periodic. Put $D=d(d+1)/2$. For fixed $\ell\ge1$,
$c>0$ and $0<\theta\le1$, uniformly over intervals
$(I,I+W]\subseteq(N,2N]$ with $W\ge cN^\theta$,
\begin{equation}\label{eq:local}
           H(\mu)\ \ge\
           \frac{\ell\theta\log b}{2d+(D-d)\theta}-o(1)
           \qquad(N\to\infty).
\end{equation}
Consequently
\begin{equation}\label{eq:global}
   p(\ell)\ge b^{\ell/(D+d)}\quad(\ell\ge1),\qquad
   h\ge\frac{2\log b}{d(d+3)} .
\end{equation}
\end{theorem}

For $d=1$ the last bound reads $h\ge(\log b)/2$.
The strict inequalities in Corollary~\ref{cor:strict} need not stay
strict upon taking an infimum. The graph theorem uses more information
at equality than the value of $h$ alone. The binary problem in base
three lies outside the range of Theorem~\ref{th:binary}.

\begin{corollary}[Derivatives]\label{cor:deriv}
Let $d\ge1$ be an integer. Suppose the digits are not eventually
periodic and $h<2\log b/(d(d+3))$. Then $1$ and the values
$f^{(j)}(1/b)$ for $0\le j\le d$ are linearly independent over $\Q$.
If $h=0$ the same holds for the entire family with $j\ge0$.
\end{corollary}

\subsection{Related results}
The questions of Erd\H os and Graham about sums of distinct terms
$n2^{-n}$ include the multiplicity problem for a fixed rational target
(Erd\H os problem 261). Borwein and Loring~\cite{BL} studied representations
and gaps between successive indices. Tengely, Ulas and Zygad\l o~\cite{TUZ}
studied the finite equation with target $n2^{-n}$.
Here we fix one infinite digit sequence. Counting its factors gives
no count of other representations of its value.

For an infinite $S\subseteq\{1,2,\ldots\}$, Wang
\cite[Theorem~1.1]{Wang} takes $a_n=\mathbf 1_{n\in S}$ and any
nonzero rational polynomial, including constants. If $S_P\in\Q$, then
for each $0<\theta\le1$ there is $\kappa>0$ such that
$|S\cap(N,N+W]|\ge\kappa W$ for all large $N$ and $N^\theta\le W\le N$.
If $a$ is the least positive integer with $aP\in\Z[x]$, then
$\kappa$ can be chosen in terms of $b,P,\theta$ and the part coprime
to $b$ of the reduced denominator of $aS_P$. The cutoff may also
depend on $S$ and $S_P$. Periodic supports are included. Positive support
density alone is
compatible with bounded factor complexity, as alternating digits show.
Our estimate concerns the full block distribution and excludes
eventually periodic sequences. Its error is for a fixed sequence and weight.

For $b=2$ and $P(x)=x$, Davis~\cite{Davis} proves that rationality
without eventual periodicity implies $p(\ell)>2^{\ell/100}$ for all
sufficiently large $\ell$. Corollary~\ref{cor:strict} gives
$p(\ell)>2^{\ell/2}$ at every positive length. The repeated-word slopes
and comparison with a periodic continuation come from Davis's argument.
We also draw on Wang's integer remainders, polynomial interpolation
and counting of integer samples \cite[Lemmas 2.4 and 3.3]{Wang}.
We group interpolants by their full coefficient denominator and
count prefixes using the observed block frequencies. At the critical
growth rate we use the distribution of lattices attached to these
prefixes and a separate argument for their translates.

The complexity theorem of Adamczewski and Bugeaud~\cite{AB} concerns
the ordinary digits of an algebraic irrational. With a nonconstant
weight and infinite support the coefficients $P(n)a_n$ are unbounded,
so they do not form such a digit expansion. Counts of rational points
in missing-digit sets, as in Chow, Varj\'u and Yu~\cite{CVY}, concern
another aspect of this problem. Our slopes may fall outside the digit
set, and the required neighbourhood depends on the denominator.

\subsection{Proof outline}
Section~\ref{sec:tails} identifies a periodic tail once its weighted
remainder agrees with that of a short periodic continuation.
Section~\ref{sec:entropy} proves Theorem~\ref{th:poly} by interpolating
the remainders at repeated words. A count by denominator shows that
almost every position on the block grid begins a prefix carrying enough
information. Tiling the interval by these prefixes gives \eqref{eq:local}.

At the critical radius $\sqrt b$, the graph allows on the order of
$b^{n/2}$ words of length $n$, comparable to the number of positions
we use.
Section~\ref{sec:critical} uses a short-vector estimate to show that a
positive proportion of the choices actually occur. Each occurrence
locates a point of an affine lattice in a thin set of directions.
Section~\ref{sec:stationary} passes to a stationary law with Haar
linear marginal. In Section~\ref{sec:four}, recurrence supplies four
directions in one translate. They force an atomic part in the conditional
law of the translate. Invariance under shears then rules out the incidence.

\section{Integer remainders and periodic tails}\label{sec:tails}

Multiplication by a nonzero rational number preserves rationality of
$S_P$. We may take $P\in\Z[x]$ of degree $d$ with leading coefficient
$A>0$. If $S_P$ is rational, fix $Q\in\Z_{>0}$ with $QS_P\in\Z$.
Subtracting the first $i$ terms and multiplying by $Qb^i$ gives
\begin{equation}\label{eq:carry}
 X_i=Q\sum_{j\ge1}P(i+j)a_{i+j}b^{-j}\in\Z,\qquad
 X_{i+1}=bX_i-QP(i+1)a_{i+1}\qquad(i\ge0).
\end{equation}
We write $X'_i$ for the scaled remainder of a proposed continuation.
It satisfies the same recursion with its own digits and may fail to be
integral.

If a tail after $i$ is periodic of period $r$, its scaled remainder
belongs to $(b^r-1)^{-(d+1)}\Z$ for any positive integer $Q$.
Indeed, for $1\le j\le r$, the series
$\sum_{k\ge0}P(i+j+kr)t^k$ has denominator $(1-t)^{d+1}$ and integral
numerator of degree at most $d$, by finite differences. At $t=b^{-r}$
the factor $b^{-j}$ is absorbed since $r(d+1-m)-j\ge0$ for every
numerator exponent $m\le d$. Summing over $j$ proves the assertion,
and hence rationality of $S_P$ for every eventually periodic sequence.

For a nonzero constant $P$ the converse follows from the ordinary
remainders $U_i=\sum_{j\ge1}a_{i+j}b^{-j}$. If $U_0$ is rational, the
recursion $U_{i+1}=bU_i-a_{i+1}$ keeps all $U_i$ on a finite grid in
$[0,1]$. Reaching $0$ or $1$ forces a constant tail. Otherwise the digit
and the next remainder are determined by $U_i$, so a repeated state
forces periodicity.

\begin{lemma}[Periodic continuation]\label{lem:period}
Fix $R\ge1$ and $d\ge1$. For all sufficiently large $i$, if
$X_i=X'_i$ for a continuation periodic after $i$ with period $r\le R$,
then the two tails agree digit by digit.
\end{lemma}

\begin{proof}
Suppose they first differ at an absolute index $t>i$. After scaling
by $b^{t-i}/Q$, the difference there has magnitude at least $P(t)$,
which is positive for large $i$. To cancel it, later digits can each
contribute at most $b-1$ units in the opposite direction. At $t+r$
at least one of these units is lost. Indeed, if the actual digit at
$t$ is larger, the periodic digit there is at most $b-2$, and the
same holds at $t+r$. If it is smaller, the periodic digit is at least
one at both places. The total possible compensation is therefore at most
\[
 (b-1)\sum_{j\ge1}P(t+j)b^{-j}-P(t+r)b^{-r}
       =P(t)+O(t^{d-1})-P(t+r)b^{-r}<P(t).
\]
The equality follows by expanding the polynomial and summing geometric
moments. The last inequality is uniform for $1\le r\le R$.
\end{proof}

\section{Entropy on a polynomial scale}\label{sec:entropy}

Assume the hypotheses of Theorem~\ref{th:poly} and use the normalization
of Section~\ref{sec:tails}. Constants may depend on $b,P,Q,\ell,c,\theta$
and fixed auxiliary exponents. All estimates below are uniform in the
window, the words and the chosen occurrences. Write
\[
 H_0=\log_b N,\qquad J=\log_b W,\qquad
 L=\left\lceil 2dH_0+(D-d)J+4\log_b H_0\right\rceil .
\]
Thus $L=O(\log N)=o(W)$. A start is a row $i=I+t$ with
$t\in\{0,\ell,2\ell,\ldots\}$ and $t+L\le W$. The next $L$ digits
form its word. For a finite word $w$ put $u_w=\sum_{j=1}^{|w|}w_jb^{-j}$.

\subsection{Interpolation at repeated words}
For a length-$L$ word $w$ define the polynomial
\[
 F_w(T)=Q\sum_{j=1}^L P(I+T+j)w_jb^{-j},\qquad [T^d]F_w=QA u_w .
\]
At each occurrence $|X_{I+t}-F_w(t)|\ll N^d b^{-L}$. For words with
a common prefix of length $K\le L$,
$\sup_{[0,W]}|F_w-F_{w'}|\ll N^d b^{-K}$.
Both bounds follow by majorizing the omitted terms by a constant times
$b^{-K}\sum_{s\ge1}(2N+K+s)^d b^{-s}$, using $K=L$ for the first bound.

\begin{lemma}\label{lem:interp}
Suppose $w$ occurs at least $d+1$ times. For large $N$ there is a unique
$G\in\Q[T]$ of degree at most $d$ with $G(t)=X_{I+t}$ at all its starts.
Let $B$ be the least positive integer with $BG\in\Z[T]$ and $G_d=[T^d]G$.
Then $B\le W^D$ and
\begin{equation}\label{eq:interp}
 B|G_d-QA u_w|\ll N^{-d}H_0^{-4},\qquad
 B\sup_{[0,W]}|G-F_w|\ll (W/N)^d H_0^{-4}.
\end{equation}
\end{lemma}

\begin{proof}
Interpolate at any $d+1$ distinct starts, using the coordinates $t$.
Since the sampled values are integers, the denominator $B$ divides
the absolute Vandermonde determinant
$\Delta$, a product of $D$ differences each at most $W$ in modulus.
For column $k$ of the power basis, $0\le k\le d$, every cofactor is
$O_d(W^{D-k})$ since the remaining exponents sum to $D-k$.
Cramer's rule applied to the errors gives
\[
        B\,|[T^k](G-F_w)|\ll W^{D-k}N^d b^{-L}.
\]
Taking $k=d$, then summing after multiplication by $W^k$, gives
\eqref{eq:interp}. At every other occurrence,
$B|G(t)-X_{I+t}|\ll W^D N^d b^{-L}=o(1)$.
This is the absolute value of an integer, hence zero. Uniqueness follows
from the original $d+1$ nodes, even if $G_d=0$.
\end{proof}

\subsection{Integer samples}
We need a bound involving all coefficients. In comparison,
\cite[Lemma~3.3(2)]{Wang} uses the reduced denominator of the leading
coefficient and the exponent $1/D$ for degree $d$.

\begin{lemma}\label{lem:samples}
Fix $d\ge1$. Let $G\in\Q[T]$ have degree at most $d$ and denominator
$B$ as above.
For any $\eps>0$,
\begin{equation}\label{eq:samples}
 \#\{t\in\Z\cap[0,W):G(t)\in\Z\}
           \ll_{d,\eps} B^\eps(1+WB^{-1/d}).
\end{equation}
\end{lemma}

\begin{proof}
Set $F=BG$. For each prime power $p^e\Vert B$ put $j=\lceil e/d\rceil$.
The roots of $F$ modulo $p^e$ occupy at most $d$ classes modulo $p^j$.
Otherwise take $d+1$ such integers in distinct classes. In the Lagrange
interpolation formula for $F$, each denominator has $p$-adic valuation
at most $d(j-1)<e$. Each numerator polynomial has coefficients divisible
by $p^e$ because it contains the sampled value as a factor. Thus every
coefficient of $F$ is divisible by $p$, contradicting minimality of $B$.
The Chinese remainder theorem leaves at most $d^{\omega(B)}$ classes
modulo the product of the $p^j$, which is at least $B^{1/d}$.
Here $\omega$ counts distinct prime factors. Since $d\le p^\eps$
for all but finitely many primes, $d^{\omega(B)}\ll_{d,\eps} B^\eps$.
This also gives \eqref{eq:samples} for $B=1$.
\end{proof}

\subsection{Prefixes of small information content}
Fix
\[
           0<\alpha<\frac{\theta}{2d+(D-d)\theta}.
\]
Give each $\ell$-block $u$ the score $-\log_b\mu(u)$, interpreted as
$+\infty$ when $\mu(u)=0$. Add scores over disjoint blocks.
For $h$ a positive multiple of $\ell$, at most $b^{\alpha h}$ strings
of length $h$ have score below $\alpha h$. Each has probability greater
than $b^{-\alpha h}$ under the product law with marginal $\mu$.
We allow the empty string separately.

Call a start exceptional if every nonempty prefix of its word of length
divisible by $\ell$ has score below $\alpha$ times that length.
The number of possible words at such starts is at most
$b^\ell b^{\alpha L}$, allowing for the incomplete last block. Since
$H_0/J\le1/\theta+o(1)$ and $\log H_0=o(J)$, we have
$b^{\alpha L}\le W^{1-\delta}$ for some fixed $\delta>0$ and all
large $N$. Choose $\eps>0$ with
\[
                    D\eps<\delta,\qquad 2\alpha+\eps<1/d .
\]
This is possible since $\theta\le1$. Words occurring at most $d$ times
contribute $o(W)$ exceptional starts. The same holds for interpolants
with $B>W^d$, since Lemmas~\ref{lem:interp} and~\ref{lem:samples}
give $O(W^{D\eps})$ starts per word.

For $B\le W^d$ consider a dyadic range $V\le B<2V$, $V\le W^d$.
Use the two prefix lengths
\[
 h=\ell\left\lfloor\frac{2\log_b V}{\ell}\right\rfloor,\qquad
 K=\left\lceil\log_b(VN^d)+2\log_b H_0\right\rceil .
\]
Both are at most $L$ since $V\le W^d\le N^d$.
The $h$-prefix confines $QA u_w$ to an interval of length
$O(b^{-h})=O(V^{-2})$. By \eqref{eq:interp}, the enlargement needed
to include $G_d$ is $O(N^{-d}H_0^{-4}/V)=O(V^{-2})$.
Distinct values of $G_d$ differ by at least $1/(4V^2)$, since their
reduced denominators are less than $2V$. There are therefore
$O(V^{2\alpha})$ possible values of $G_d$ at exceptional starts.

Fix one such value. The numbers $u_w$ now have diameter
$O(N^{-d}H_0^{-4}/V)=o(b^{-K})$. Each $K$-prefix corresponds to a
separate half-open interval of length $b^{-K}$ for the finite sum
$u_w$. At most two prefixes occur. For the same $K$-prefix,
\[
       V\sup_{[0,W]}|G-G'|
               \ll H_0^{-4}+VN^d b^{-K}=o(1).
\]
At the $d+1$ interpolation nodes for $G$ its values are integers and
those of $G'$ lie in $(1/B')\Z$ with $B'<2V$. The polynomials agree
there and hence coincide. Thus there are $O(V^{2\alpha})$ pairs
$(G,\text{$K$-prefix})$. All starts in a pair are distinct integer
samples of that one polynomial, even when their full words differ.

By \eqref{eq:samples}, each pair contributes $O(WV^{\eps-1/d})$ starts,
since $V\le W^d$. For any dyadic $M\ge1$ the total from $M\le B\le W^d$
is at most
\begin{equation}\label{eq:sum}
             O\bigl(WM^{2\alpha+\eps-1/d}\bigr),
\end{equation}
by a geometric sum, with a constant independent of $M$.

\subsection{Bounded denominators and tiling}
If at least $\rho W$ starts were exceptional for some $\rho>0$ along
an unbounded sequence of $N$, choose $M$ so that \eqref{eq:sum} is
less than $\rho W/3$. For large $N$ one of the bounded number of
remaining pairs would contain $\gg W$ starts. In increasing order two
consecutive members must be at distance $1\le r\le R$ for a fixed $R$.
The common $K$-prefix overlaps itself and has period $r$ since $K>R$.

At the earlier row $i$ repeat its first $r$ digits forever. The
resulting remainder $X'_i$ agrees with the actual one up to an error
$O(N^d b^{-K})=o(1)$. By Section~\ref{sec:tails},
$(b^r-1)^{d+1}(X_i-X'_i)$ is integral. As $r\le R$, the difference
vanishes for large $N$. Lemma~\ref{lem:period} contradicts the assumed
nonperiodicity. This proves that the number of exceptional starts is
$o(W)$ uniformly.

Starting from the left, while at least $L$ digits remain, take a
prefix of positive length divisible by $\ell$ whose score is at least
$\alpha$ times its length. At an exceptional start skip one block
instead. Skips and the final remainder cost $o(W)$ digits. Nonnegativity
of scores gives
\[
     \left\lfloor W/\ell\right\rfloor H(\mu)/\log b
                     \ \ge\ \alpha(W-o(W)).
\]
Take the lower limit as $N\to\infty$ and let $\alpha$ increase to
its upper endpoint.
This proves \eqref{eq:local}. Take $I=W=N$, $\theta=c=1$ and use
$H(\mu)\le\log p(\ell)$ to obtain \eqref{eq:global}.
This completes the proof of Theorem~\ref{th:poly}.

\begin{proof}[Proof of Corollary~\ref{cor:deriv}]
Put $\mathcal D=z\,d/dz$. At $z=1/b$ the values of $\mathcal D^j f$
are $S_{x^j}$ by termwise differentiation. The product rule gives
\[
             \mathcal D^j f(z)=
                \sum_{k=0}^j c_{jk}z^k f^{(k)}(z),\qquad
                c_{jk}\in\Z,\quad c_{jj}=1,
\]
by induction starting with $c_{00}=1$. At $1/b$ this triangular
change of basis has diagonal $b^{-j}$ and is invertible over $\Q$.
A nontrivial relation with $1$ therefore gives a rational $S_P$ for
some $0\ne P\in\Q[x]$ of degree $k\le d$. A constant weight is excluded
by Section~\ref{sec:tails}. For $k\ge1$, Theorem~\ref{th:poly} gives
$h\ge2\log b/(k(k+3))\ge2\log b/(d(d+3))$, a contradiction.
At zero entropy this applies to every finite relation.
\end{proof}

\section{How many critical words occur?}\label{sec:critical}

We now prove Theorem~\ref{th:graph}. It suffices to rule out rationality
for non-eventually-periodic digits and $P(x)=Ax+C$, with
$A\in\Z_{>0}$ and $C\in\Z$. Fix one path spelling the tail.
It eventually stays in one strongly connected component, since the
graph of components is acyclic. Let $\lambda$ be the spectral radius
of that component. It supports a cycle, so $\lambda\ge1$.
A positive right Perron vector shows that the number of paths of
length $\ell$ inside it is $O(\lambda^\ell)$, by comparing the vector
of ones to a multiple of the Perron vector. Earlier starts add only
$O(1)$ factors. Thus $h\le\log\lambda$, and Theorem~\ref{th:poly}
excludes $\lambda<\sqrt b$.

Assume henceforth $\lambda=s=\sqrt b$ and $S_P\in\Q$.
Use $Q,X_i,U_i$ from Section~\ref{sec:tails} and put
\[
  k_i=Ai+C,\qquad V_i=\sum_{j\ge1}j a_{i+j}b^{-j},\qquad
  X_i=Q(k_i U_i+A V_i).
\]
We have $0\le U_i\le1$ and $0\le V_i\le b/(b-1)\le2$.
For a finite word $w$ let $v_w=\sum_{j=1}^{|w|} j w_jb^{-j}$.

\subsection{Path probabilities}
Let $r$ be a positive right Perron vector. Give each edge $e:v\to v'$
probability $p_e=r_{v'}/(s r_v)$ conditional on $v$, and write $d_e$
for its digit. These probabilities sum to one. The resulting finite
irreducible chain has a stationary distribution $\pi$ positive at
every vertex. We use this start distribution unless a vertex is specified.
A path of length $n$ from $v$ to $v'$ has conditional probability
$r_{v'}/(s^n r_v)$, comparable to $s^{-n}$ uniformly in the path.

Write $K_v$ for the ordinary base-$b$ values of infinite paths starting
at $v$, and $K=\bigcup_v K_v$. These sets are compact by continuity
on the compact path spaces. At depth $n$, $K$ is covered by $O(s^n)$
closed intervals of length $b^{-n}$, so it has Lebesgue measure zero.
From each vertex a word specifies at most one path. Since any value has
at most two base-$b$ expansions, the random infinite value $U$ has
no atoms even conditional on the initial vertex.

\subsection{Two equidistribution results}
We need two results of B\'enard, He and Zhang~\cite{BHZ}.
The numbering below is that of version~4 of their preprint. On
$X=\SL(\R)/\SL(\Z)$, the space of unimodular lattices in $\R^2$,
write $m$ for Haar probability and put
\[
 a(t)=\begin{pmatrix}\sqrt t&0\\0&1/\sqrt t\end{pmatrix},
 \qquad u(z)=\begin{pmatrix}1&z\\0&1\end{pmatrix}.
\]
Matrices act on columns on the left. Both results allow countable
support. We state just the conclusions we use.

\begin{itemize}
\item \emph{Expanding translates} \cite[Theorem B$'$ and (1.4)]{BHZ}.
Let $\sigma$ be a stationary probability for random affine maps
$x\mapsto rx+c$ on $\R$ with no common fixed point and
$\E(|r|^\eps+|r|^{-\eps}+|c|^\eps)<\infty$ for some $\eps>0$.
There exists $\beta>0$ such that for $t>1$,
\begin{equation}\label{eq:BHZ}
 \int F(a(t)u(z)\Z^2)\,d\sigma(z)
       =m(F)+O\bigl(t^{-\beta}S_{\infty,1}(F)\bigr).
\end{equation}
Here $F$ is smooth and bounded with bounded first derivatives along
the group. The norm sums the sup norms of $F$ and these derivatives
in a fixed Lie algebra basis. The initial lattice is fixed.
\item \emph{Random walks} \cite[Theorem C$'$]{BHZ}.
Let $g$ be a random matrix of the form
$a(t)u(z)$, $t>0$, with $\E\|g\|^\eps<\infty$ for some $\eps>0$
and $\E\log\|g(1,0)^{\mathsf T}\|>0$. If the support is not
simultaneously diagonalizable, independent successive left products
send every fixed lattice to $m$ in distribution.
\end{itemize}

Fix a vertex $v$. The first positive return time $H$ to $v$ has
an exponential tail. From any vertex, including $v$, the chance of
visiting $v$ in a bounded positive number of steps is uniformly bounded
below, so one can iterate this bound. For a first-return word $w$,
$|w|=H$, use the map
\[
                      z\longmapsto -Q u_w+b^{-H}z.
\]
By the Markov property the law of $-QU$ from $v$ is stationary for
these maps. Their translations are bounded and
$\E b^{\eps H}<\infty$ for small $\eps>0$. A common fixed point would
make every composition send the bounded interval of possible tails
within $O(b^{-k})$ of that point after $k$ returns. This contradicts
nonatomicity. Thus \eqref{eq:BHZ} applies from every vertex.

\subsection{Short vectors}
For a word $w$ of length $n$ put $N=s^n$. This scale need not be an
integer. Since $N^2=b^n$, it is convenient to use the lattice and
matrices
\[
 L_w=\{(k/N,N(kQ u_w-j)): k,j\in\Z\},\qquad
 g_e=\begin{pmatrix}1/s&0\\Qd_e/s&s\end{pmatrix}.
\]
Then $L_{\varnothing}=\Z^2$ and $L_{w d_e}=g_e L_w$, since
$u_{w d_e}=u_w+d_e b^{-n-1}$. Write $\sys(L)$ for the shortest
nonzero Euclidean vector length in $L$.

\begin{lemma}\label{lem:cusp}
There is $\gamma>0$ such that for every initial vertex and every $r>0$,
the random path prefix of length $n\ge1$ satisfies
\begin{equation}\label{eq:cusp}
                 \Prob(\sys(L_w)\le r)\ll r^2+N^{-\gamma}.
\end{equation}
\end{lemma}

\begin{proof}
Replace $u_w$ by the infinite value $U$ of the sampled continuation.
After the rotation $(x,y)\mapsto(-y,x)$ the resulting lattice is
$a(N^2)u(-QU)\Z^2$, where $a(t)$ denotes the diagonal matrix above.
The replacement is a shear of parameter $N^2 Q(U-u_w)$, bounded by
$Q$. It suffices to estimate the rotated lattice with radius enlarged
by a fixed factor depending only on $Q$.

For radius $\rho<1/2$ take a nonnegative smooth function $\psi$ equal
to one on the unit ball and supported inside the ball of radius two.
Use the test
\[
                  F_\rho(L)=\sum_{v\in L_{\rm prim}}\psi(v/\rho),
\]
where the sum runs over primitive vectors. It dominates the event of a
vector of length at most $\rho$. The sum is locally finite. At most
one opposite pair contributes, since two independent vectors of length
less than $2\rho$ would have determinant of magnitude below one.
Differentiating along a fixed Lie algebra element $Z$ gives a factor
$Z(v/\rho)$ on the support. Hence $S_{\infty,1}(F_\rho)\ll1$ uniformly.
The primitive Siegel formula gives
$m(F_\rho)=\rho^2\int_{\R^2}\psi/\zeta(2)$
(see \cite[proof of Lemma~7.8]{BHZ}).
Apply \eqref{eq:BHZ} with $t=N^2$ and take $\gamma$ to be the minimum
of $2\beta$ over the finitely many vertices. For larger radii the bound is immediate.
\end{proof}

\subsection{Slopes of repeated words}
Fix $\tau>0$ with $A\tau<1/4$ and $40 A^2Q\tau^2<1/2$.
Use all integer rows $i\in[\tau N,2\tau N)$, with $N=s^n$. For large
$n$ they lie in the chosen path and $A\tau N/2\le k_i\le3A\tau N$.
Let $w$ be the $n$ digits following $i$. Splitting the remainder
at $i+n$ gives
\begin{align}
 X_i&=Q(k_i u_w+A v_w)+E_i,\label{eq:truncate}\\
 E_i&=QN^{-2}\bigl((k_i+An)U_{i+n}+A V_{i+n}\bigr),
                  \qquad 0\le E_i\le4AQ\tau/N .\label{eq:error}
\end{align}

\begin{lemma}\label{lem:many}
For some $c_0>0$ and all sufficiently large $n$, at least $c_0N$
distinct length-$n$ words occur at these rows.
\end{lemma}

\begin{proof}
For each repeated word choose any two occurrences $i<j$ and attach
to the word the reduced fraction
\[
                       \frac pq=\frac{X_j-X_i}{k_j-k_i},\qquad q>0 .
\]
This includes zero with $q=1$. Subtraction in \eqref{eq:truncate}
and $k_j-k_i=A(j-i)$ give
\begin{equation}\label{eq:slope}
 q\le A\tau N,\qquad
 |qQ u_w-p|\le4AQ\tau/N,\qquad
 |qQ U_i-p|\le5AQ\tau/N
\end{equation}
at every occurrence of the word. The last bound uses
$|U_i-u_w|\le N^{-2}$.

\smallskip
\noindent\emph{Cost of one fraction.}
Partition all words assigned $p/q$ by their first
$k=\lfloor\log_b(qN)\rfloor$ digits. Here $k\le n$, and only $O(1)$
parts occur, since the finite $u_w$ lie in an interval of length
$O(1/(qN))$ and the prefix cells have length $b^{-k}\ge1/(qN)$.
In one part
\[
 qAQ|v_w-v_{w'}|\le qAQ(k+2)b^{-k}\ll(\log N)/N .
\]
Moreover
\[
   |(qX_i-k_i p)-qAQv_w|
       \le k_i|qQ u_w-p|+qE_i\le16A^2Q\tau^2 .
\]
Thus all the integers $qX_i-k_i p$ in a part coincide for large $n$.
Differences of rows in that part satisfy $q\mid A(j-i)$, so their
spacing is at least $q/A$. A fraction accounts for $O(N/q)$ rows.

\smallskip
\noindent\emph{Bounded denominators.}
For each fixed bound on $q$ the total cost is $o(N)$. Otherwise, since
\eqref{eq:slope} allows only finitely many such fractions, one fraction
and one part per scale would account for $\gg N$ rows along a subsequence.
Two of their rows have bounded positive distance. Pass to a subsequence
with the same distance $r$ and the same first $r$ digits after the earlier
row $i$. The common prefix of length $k\to\infty$ has period $r$ by overlap.
Repeating these $r$ digits gives a fixed ordinary value $z=p/(qQ)$
by \eqref{eq:slope} and convergence of the prefixes.

For this periodic continuation,
$X'_{i+r}-X'_i=QArz=Arp/q=X_{i+r}-X_i$, the last equality coming
from the common integer intercept. The same $r$ digits in the two
recurrences \eqref{eq:carry} also give
$X_{i+r}-X'_{i+r}=b^r(X_i-X'_i)$. Hence $X_i=X'_i$, contrary to
Lemma~\ref{lem:period} and nonperiodicity.

\smallskip
\noindent\emph{Intermediate denominators.}
Let $V$ be dyadic, $2\le V\le A\tau N$, and consider $V\le q<2V$.
For $0<\xi<\min(1/2,\gamma)$ put
\[
 T=\min\{(N/V)^\xi,V^\xi\},\qquad
 h_1=\lceil\log_s(VT)\rceil,\qquad M=s^{h_1}.
\]
We have $VT\le M<sVT$, $T^2\le N/V$ and $h_1\le n$ since $VT\le N$.
Take one realizing row for each fraction and its actual prefix $w'$
of length $h_1$. Since $|U_i-u_{w'}|\le M^{-2}$,
\[
     q/M\le2/T,\qquad
     M|qQ u_{w'}-p|\le5AQ\tau M/N+2QV/M\ll1/T .
\]
These are the absolute coordinates of a nonzero vector in $L_{w'}$.
Every admissible $h_1$-word has probability $\gg1/M$ under stationary
sampling, by retaining one realizing path. Lemma~\ref{lem:cusp} leaves
at most $O(M(T^{-2}+M^{-\gamma}))$ possible prefixes.
For each prefix the fractions lie in an interval of length
$Q M^{-2}+10AQ\tau/(VN)=O(V^{-2})$. Their spacing is at least
$1/(4V^2)$, so there are $O(1)$ of them per prefix. Multiplication by
the cost per fraction bounds the number of rows by
\[
  O\bigl(N(T^{-1}+T V^{-\gamma})\bigr)
   = O\bigl(N((V/N)^\xi+V^{-\xi}+V^{\xi-\gamma})\bigr).
\]

Sum over dyadic $H_1\le V\le\delta N$. The result is
$O(N(\delta^\xi+H_1^{-\xi}+H_1^{\xi-\gamma}))$.
Choose $H_1$ large and $\delta>0$ small, both fixed, then take $n$
large enough to handle the bounded denominators. Together these ranges
use fewer than half of the $\tau N+O(1)$ rows. Among the remaining
rows, a singleton accounts for one row and a repeated word for
$O(1/\delta)$ rows, since its denominator exceeds $\delta N$.
This proves the lemma.
\end{proof}

\section{A stationary law for translated lattices}\label{sec:stationary}

Let $Y$ be the space of translates of unimodular lattices, called
grids. The map $\pi_X:Y\to X$ sends a grid to its difference lattice.
It is a torus bundle. In a local section choosing a matrix $L$ for
each lattice, grids have the form $L(\Z^2+z)$ with $z\in\R^2/\Z^2$.
In particular the projection is proper, since a compact subset of
the base is covered by finitely many compact neighbourhoods over
each of which the bundle is trivial.

Sample a stationary path of length $n$. Keep its terminal vertex and
the grid
\[
                        Y_w=L_w+(0,NAQv_w).
\]
The translation records the second term in \eqref{eq:truncate}.
Appending an edge $e$ gives
\begin{equation}\label{eq:update}
             Y_{w d_e}=g_e Y_w+
                   \left(0,\frac{AQ(n+1)d_e}{sN}\right).
\end{equation}
The extra translation tends uniformly to zero. The laws of the linear
lattices are tight by \eqref{eq:cusp} and Mahler's compactness criterion.
Indeed, one first makes $N^{-\gamma}$ small, then uses a small radius
and handles the finitely many early laws separately. Properness gives
tightness for the joint laws on vertices and grids.

Take a weak limit along a subsequence of their Ces\`aro averages over
$n=1,\ldots,k$ as $k\to\infty$. Its vertex marginal is $\pi$.
Denote its conditional grid laws by $\eta_v$. For each edge
$e:v\to v'$ put $\alpha_e=\pi_v p_e/\pi_{v'}$. At a fixed terminal
vertex these numbers sum to one, and
\begin{equation}\label{eq:stationary}
                    \eta_{v'}=\sum_{e:v\to v'}\alpha_e(g_e)\push\eta_v .
\end{equation}
Indeed, for a continuous compactly supported test, tightness and
continuity on compact sets make the translation error in
\eqref{eq:update} tend to zero. Shifting the average by one index
changes only its two endpoint terms.

\begin{lemma}\label{lem:haar}
For every vertex $v$, the projected law $m_v=(\pi_X)\push\eta_v$ equals $m$.
\end{lemma}

\begin{proof}
In Lemma~\ref{lem:cusp} the shear taking a prefix lattice to the
lattice of the infinite expansion is bounded, but it depends on the
path. This comparison alone does not identify the limiting law of the
prefix lattices. We instead exploit the return products in the
stationarity equation.

Project \eqref{eq:stationary} and expand
it backwards from $v$ until the previous visit to $v$. The probabilities
$\alpha_e$ describe the reversed stationary chain, which is finite and
irreducible. Its return time has an exponential tail, so the mass still
unexpanded after $j$ steps tends to zero. Along a first-return loop
$e_1,\ldots,e_H$ written in forward order,
\[
           \prod_{i=1}^{H}\alpha_{e_i}=\prod_{i=1}^{H}p_{e_i},
   \qquad  g_w=g_{e_H}\cdots g_{e_1}.
\]
The probabilities telescope, and this order of multiplication arises
because the last incoming edge acts on the outside of the pushforward.
Thus $m_v$ is stationary for the forward first-return products.

After conjugation by the quarter turn used in Lemma~\ref{lem:cusp},
the product becomes
\[
                  \begin{pmatrix}s^H&-Qs^H u_w\\0&s^{-H}\end{pmatrix}
                    =a(b^H)u(-Qu_w).
\]
Its norm is $O_Q(s^H)$, with a finite positive moment by the return
tail. The mean logarithmic expansion on the first axis is
$(\E H)\log s>0$. In the original coordinates the normalized slope
$z=-y/(Qx)$ is sent by $g_e$ to $bz-d_e$, hence by $g_w$ to
$b^H(z-u_w)$. The finite fixed point is $u_w/(1-b^{-H})$.
These points cannot all agree, since multiplying them by $-Q$ gives
the fixed points of the return contractions in Section~\ref{sec:critical}.
Two such expanding affine maps with different fixed points do not
commute, as is seen by composing them in the two orders. The matrices
are therefore not simultaneously diagonalizable.

Theorem C$'$ of \cite{BHZ} now gives convergence to Haar probability
from every fixed lattice for the conjugated walk, hence also for the
original walk. Integrate the convergence for bounded smooth compactly
supported tests against the stationary $m_v$ and use dominated convergence.
This gives $m_v=m$ without any assumption of aperiodicity of the chain.
\end{proof}

Define an incidence event at each vertex by
\[
 E_v=\{Y_0\in Y:\ \exists (x,y)\in Y_0,\quad
          A\tau/2\le x\le3A\tau,\quad -y/(Qx)\in K_v\}.
\]
Here the restriction to continuations from $v$ will matter at returns.

\begin{lemma}\label{lem:incidence}
The stationary law satisfies $\sum_v\pi_v\eta_v(E_v)>0$.
\end{lemma}

\begin{proof}
For each distinct word in Lemma~\ref{lem:many} retain one actual
occurrence at $i$ and its path, with terminal vertex $v$. These path
events are disjoint and each has probability $\gg1/N$. In $Y_w$ take
$k=k_i$ and $j=X_i$ in the definition of $L_w$. By
\eqref{eq:truncate}--\eqref{eq:error} the point is
\[
 (x,y)=(k_i/N,-N E_i),\qquad
 -\frac{y}{Qx}
      =U_{i+n}+\frac{An U_{i+n}+A V_{i+n}}{k_i}.
\]
The first term belongs to $K_v$ and the correction is $O((n+1)/N)$.
Thus for each fixed $\eps>0$, replacing the slope condition by
$\dist(-y/(Qx),K_v)\le\eps$ gives probability bounded below by the
same positive constant for all sufficiently large $n$.

Each enlarged event is closed. Its target in the plane is compact,
and in local coordinates for a convergent sequence of grids, points
in this target have bounded integer labels. One can therefore pass to
a constant label along a subsequence. The closed-set inequality for
weak convergence preserves the lower bound along the chosen averages.
Let $\eps\downarrow0$. A fixed grid has only finitely many points in
the target for $\eps=1$, so the intersection gives exactly $E_v$.
\end{proof}

\section{Four directions and the atomic part}\label{sec:four}

Write $\mathcal F$ for the grids containing four points $(x_j,y_j)$
with $x_j\ne0$, distinct slopes $y_j/x_j\in -QK$, and not all on one
affine line. The key feature of four slopes is a dimension count.
At scale $b^{-h_1}$ each slope needs $O(b^{h_1/2})$ intervals.
The grid space has dimension five. In local coordinates where four
slopes vary independently, the corresponding covering bound has
exponent $4/2+1=3$, the dimension of $X$. This is precisely the
exponent at which a bound on the average number of pieces above a
base point becomes available.

\begin{lemma}\label{lem:fibres}
The set $\mathcal F$ is Borel. For $m$-almost every lattice, only
countably many of its translates belong to $\mathcal F$.
\end{lemma}

\begin{proof}
Work locally with coordinates $(L,t)$ for a grid $L\Z^2+t$,
$L\in\SL(\R)$ and $t\in\R^2$. Fix four integer labels $k_j$ giving
points $(x_j,y_j)=Lk_j+t$. Where the first coordinates are nonzero,
the slopes $z_j=y_j/x_j$ are distinct and the four points are not
collinear, the map to the four slopes has rank four.

Indeed, infinitesimal left multiplication of the whole grid by a
trace-zero matrix with rows $(a,c)$ and $(d,-a)$ changes the slopes
by the values of $d-2az-cz^2$ at the $z_j$. This gives rank three.
Translations supply the vectors $(1/x_j)_j$ and $(-z_j/x_j)_j$.
If both were already in this span, there would be polynomials $P,R$
of degree at most two with $P(z_j)=1/x_j$ and $R(z_j)=z_j/x_j$.
Then $zP(z)-R(z)$ has four distinct roots and degree at most three,
so vanishes identically. Hence $P(z)=a_0+a_1 z$ and
$a_0x_j+a_1y_j=1$ for every $j$, contradicting noncollinearity.

By the submersion theorem the slopes together with one more coordinate
give local smooth coordinates. Cover the indicated open set by
countably many compact coordinate boxes small enough that the inverse
chart and its projection to base coordinates are Lipschitz.
Within each box the slope constraints define a compact set. Taking
the countable union over boxes, charts and labels proves Borel
measurability.

At depth $h_1$ use closed intervals of length $Q b^{-h_1}$ covering
$-QK$ in each slope coordinate, and subdivide the remaining interval
at scale $b^{-h_1}$. Intersect with the box. This gives
$O(s^{4h_1}b^{h_1})=O(b^{3h_1})$ compact pieces of diameter
$O(b^{-h_1})$ covering its constrained set. Each projected piece has
Haar measure $O(b^{-3h_1})$ by smooth local density in dimension three.
The number of projected pieces covering a lattice thus has bounded
integral, uniformly in $h_1$ for this box. Its lower limit is finite
almost everywhere by Fatou's lemma. Any $r$ distinct points of one
fibre require at least $r$ pieces at every sufficiently fine scale.
Hence each box has finite fibres almost everywhere. Taking the
countable union proves the lemma.
\end{proof}

\begin{lemma}\label{lem:recurrence}
For each vertex $v$, $\eta_v(E_v\setminus\mathcal F)=0$.
\end{lemma}

\begin{proof}
Start with vertex $v$ and grid $Y_0$ of joint law $\pi_v\eta_v$,
then sample future edges conditionally independently of $Y_0$ given $v$,
using the Markov probabilities. Move the grid by the next $g_e$
and drop that edge from the path. This transformation preserves the
joint law by \eqref{eq:stationary} and the Markov property.
By Poincar\'e recurrence, almost every sample starting in the
incidence event returns at unbounded times $j$, possibly at other
vertices $v_j$.

Pull back a witnessing point at each return to the original grid.
Since the first coordinate is divided by $s$ at each step and the
normalized slope is sent to $bz-d_e$, the pulled-back point satisfies
\[
  \frac{A\tau}{2}s^j\le x\le3A\tau s^j,\qquad
  -\frac{y}{Qx}\in \sum_{i=1}^{j} d_{e_i}b^{-i}+b^{-j}K_{v_j}
                    \ \subseteq K_v .
\]
The inclusion follows by concatenating the sampled path with an
admissible continuation from its terminal vertex. The normalized slopes
converge to the random infinite value $U$ of that path.

For fixed $v,Y_0$, the normalized slopes of points of $Y_0$ and of
differences of pairs of its points form a countable set, omitting
verticals. Conditionally on $v,Y_0$, $U$ has no atoms. Almost surely it
avoids that entire set. Thus one can select a subsequence of distinct
slopes. Its points cannot all lie on one affine line, since $x\to\infty$
would then give the normalized slope of a difference as the limit.
Choose three noncollinear points of the subsequence and any fourth.
This proves the claim since $\pi_v>0$ for every $v$.
\end{proof}

\subsection{Transport of atoms}
Disintegrate $\eta_v$ over $m$ using Lemma~\ref{lem:haar}, writing
$\eta_{v,L}$ for its conditional probability on the torus of translates
of the lattice $L$. These disintegrations exist on the standard Borel
spaces here. Denote the atomic part by $a_{v,L}$ and its integral
against $m$ by $\eta_v^{\rm a}$. The atomic parts form a measurable kernel.
Indeed the mass at a variable point is the limit
of the kernel masses of shrinking balls in local coordinates. Restrict
the kernel to points where this limit is positive.
By Lemmas~\ref{lem:fibres} and~\ref{lem:recurrence}, almost every
conditional law gives its mass on $E_v$ to a countable set. Thus
Lemma~\ref{lem:incidence} implies
\begin{equation}\label{eq:atoms}
                     \sum_v\pi_v\eta_v^{\rm a}(E_v)>0 .
\end{equation}

Haar invariance under each $g_e$ and uniqueness of disintegration
give, for almost every $L$,
\[
 \eta_{v',L}=\sum_{e:v\to v'}\alpha_e(g_e)\push\eta_{v,g_e^{-1}L}.
\]
The same identity holds for atomic parts, since the maps on fibres
are bijections and the sum is finite. At this $v',L$ let
$a_e=(g_e)\push a_{v,g_e^{-1}L}$. Regard the atom masses as vectors
on the countable union of their supports. The squared norm is measurable,
since it is the integral of the singleton mass against the measure.
We have
\[
 \sum_e\alpha_e\|a_e\|_2^2-\|a_{v',L}\|_2^2
       =\tfrac12\sum_{e,f}\alpha_e\alpha_f\|a_e-a_f\|_2^2\ge0 ,
\]
where the sums range over incoming edges. Integrate against $m$ and
sum with weights $\pi_{v'}$. The left side sums to zero, since
$\pi_{v'}\alpha_e=\pi_v p_e$, outgoing probabilities sum to one,
and transport preserves the squared norm. All incoming weights are
positive. Hence each $a_e$ equals the average almost everywhere, and
\begin{equation}\label{eq:transport}
                     (g_e)\push\eta_v^{\rm a}=\eta_{v'}^{\rm a}
                         \qquad(e:v\to v').
\end{equation}

\subsection{Shears}
At every vertex $v$, \eqref{eq:transport} gives invariance of
$\eta_v^{\rm a}$ under each return product and its inverse.
Choose two return products with different finite fixed points on
normalized slopes, as in Lemma~\ref{lem:haar}. Their commutator is
nonidentity. Being lower triangular with both diagonal entries one,
it is a shear $S_t(x,y)=(x,y+tx)$ with $t\ne0$.
For a return product $g_w$ of length $j$,
$g_w^{-1}S_t g_w=S_{t/b^j}$. Iteration and integer powers supply a
dense subgroup of shear parameters. By continuity on bounded continuous
tests, $\eta_v^{\rm a}$ is invariant under every $S_t$.

For a fixed grid and a point with $A\tau/2\le x\le3A\tau$,
the normalized slope under $S_t$ is $-y/(Qx)-t/Q$.
The set of $t$ landing in $K_v$ has Lebesgue measure zero.
The grid has countably many points, so by invariance and Fubini's theorem,
\[
      \eta_v^{\rm a}(E_v)
       =\int_Y\int_0^1\mathbf 1_{E_v}(S_tY_0)\,dt\,d\eta_v^{\rm a}(Y_0)=0 .
\]
This contradicts \eqref{eq:atoms} and completes the proof of
Theorem~\ref{th:graph}.

\subsection*{Scope of formal verification}
A separate Lean~4 proof treats $P(x)=x$ under the hypothesis that
$p(\ell)^2<b^\ell$ for some $\ell\ge1$. It proves equivalence of
rationality and eventual periodicity, including the alphabet criterion
$m^2<b$ and its binary consequence for $b\ge5$. Its digit of index
zero is $a_1$ here. The equality case, the graph and polynomial
arguments, and the linear independence statements are proved in this
article without formal verification.

\subsection*{Use of artificial intelligence}
OpenAI Codex assisted in developing the interpolation estimates and the
lattice argument, checking their hypotheses and preparing the separate
Lean proof. It drafted the entire manuscript, including the abstract,
theorem statements, proofs, example and discussion of prior work. It also
assisted with literature searches, citation checks, the bibliography and
typesetting. The author reviewed the manuscript and its references and
takes full responsibility for the content.

\bibliographystyle{plain}
\bibliography{references}

@article{AB,
  author = {Boris Adamczewski and Yann Bugeaud},
  title = {On the complexity of algebraic numbers {I}. {E}xpansions in integer bases},
  journal = {Ann. of Math. (2)},
  volume = {165},
  pages = {547--565},
  year = {2007},
  note = {\href{https://doi.org/10.4007/annals.2007.165.547}{doi:10.4007/annals.2007.165.547}}
}

@article{BHZ,
  author = {Timoth{\'e}e B{\'e}nard and Weikun He and Han Zhang},
  title = {Khintchine dichotomy for self-similar measures},
  journal = {J. Amer. Math. Soc.},
  volume = {39},
  pages = {587--623},
  year = {2026},
  note = {\href{https://doi.org/10.1090/jams/1070}{doi:10.1090/jams/1070}.
    See \href{https://arxiv.org/pdf/2409.08061v4}{arXiv:2409.08061v4}}
}

@article{BL,
  author = {P. B. Borwein and T. A. Loring},
  title = {Some questions of {Erd{\H o}s} and {Graham} on numbers of the form
    {$\sum g_n/2^{g_n}$}},
  journal = {Math. Comp.},
  volume = {54},
  pages = {377--394},
  year = {1990},
  note = {\href{https://doi.org/10.1090/S0025-5718-1990-0990598-9}{doi:10.1090/S0025-5718-1990-0990598-9}}
}

@article{CVY,
  author = {Sam Chow and P{\'e}ter P. Varj{\'u} and Han Yu},
  title = {Counting rationals and {Diophantine} approximation in missing-digit {Cantor} sets},
  journal = {Adv. Math.},
  volume = {488},
  pages = {110807},
  year = {2026},
  note = {\href{https://doi.org/10.1016/j.aim.2026.110807}{doi:10.1016/j.aim.2026.110807}}
}

@misc{Davis,
  author = {Cinna Davis},
  title = {Aperiodic digits of a rational weighted binary sum have positive entropy},
  howpublished = {Archived note, \emph{1337isnot1337/solved-conjectures}},
  year = {2026},
  note = {\href{https://github.com/1337isnot1337/solved-conjectures/blob/a20b6adc35040d411a6a977eeb2e57267895d4d8/research/erdos-261-binary-representations/factor-complexity.md}{\texttt{factor-complexity.md}, revision \texttt{a20b6adc}}}
}

@article{TUZ,
  author = {Szabolcs Tengely and Maciej Ulas and Jakub Zygad{\l}o},
  title = {On a {Diophantine} equation of {Erd{\H o}s} and {Graham}},
  journal = {J. Number Theory},
  volume = {217},
  pages = {445--459},
  year = {2020},
  note = {\href{https://doi.org/10.1016/j.jnt.2020.05.006}{doi:10.1016/j.jnt.2020.05.006}}
}

@misc{Wang,
  author = {Han Wang},
  title = {Sparse polynomial-weighted expansions},
  howpublished = {Preprint},
  year = {2026},
  note = {\href{https://arxiv.org/pdf/2606.24972v4}{arXiv:2606.24972v4}}
}
\end{document}